\documentclass[11pt,letterpaper,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype,booktabs}
\usepackage[hmargin=1in,vmargin=0.90in]{geometry}
\usepackage{xcolor}
\definecolor{inkblue}{RGB}{27,46,135}
\usepackage[colorlinks=true,linkcolor=inkblue,citecolor=inkblue,urlcolor=inkblue]{hyperref}
\hypersetup{pdftitle={Gödel’s Topological Classification of Rotating Universes Is Incomplete},pdfauthor={C. M. Hong},pdfstartview=FitH,pdfkeywords={Bianchi IX, Einstein dust, lens spaces, finite isotropy, rotating cosmology}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\G}{G\"odel}
\newcommand{\SU}{\mathrm{SU}(2)}
\newcommand{\SO}{\mathrm{SO}(3)}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\Lie}{\mathcal L}
\title[G\"odel's classification of rotating universes]{G\"odel's Topological Classification\\ of Rotating Universes Is Incomplete}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{29 December 2026\quad DOI \href{https://doi.org/10.5281/zenodo.25752333}{10.5281/zenodo.25752333}}
\edef\archivefile{\detokenize{Godels_Topological_Classification_of_Rotating_Universes_Is_Incomplete.zip}}
\IfFileExists{\archivefile}{%
  \immediate\pdfobj stream attr {/Type /EmbeddedFile /Params << /Size \pdffilesize{\archivefile} >>} file {\archivefile}%
  \edef\efstream{\the\pdflastobj}%
  \immediate\pdfobj{<< /Type /Filespec /F (\archivefile) /EF << /F \efstream\space 0 R >> >>}%
  \edef\effile{\the\pdflastobj}%
  \pdfnames{ /EmbeddedFiles << /Names [(\archivefile) \effile\space 0 R] >> }}{}
\begin{document}
\begin{abstract}
In his 1950 congress lecture, published in 1952, \G{} assigned spherical or elliptical topology to a class of rotating universes. In the terminology that distinguishes the three-sphere from its antipodal quotient, a third possibility is missing. We construct a globally hyperbolic rotating dust spacetime with nonconstant density and space of matter lines $L(4,1)$. We prove that it admits no $C^2$ Lorentzian extension, even one breaking all the symmetries. The additional topology comes from a half-turn in the connected transitive group. More generally, the compact connected homogeneous three-manifolds carrying invariant initial data with nonzero momentum are precisely $S^3$, $\RP^3$ and $L(4,1)$, up to diffeomorphism. The weaker conclusion that space admits a spherical metric survives.
\end{abstract}
\maketitle
\section{The space of matter lines}
The lens space $L(4,1)$ admits a round metric, yet its fundamental group has order four. We show that it occurs as the space of matter lines of a rotating dust universe satisfying \G's global requirements. The example turns on the difference between a transitive action and a simply transitive one.

In his congress lecture \cite[pp.~175--176]{G}, \G{} requires positive dust density, unit timelike velocity, everywhere nonzero rotation and no nonsingular extension. Postulates I--III require symmetries transitive on the matter lines, compactness of their space and nonconstant density. A quotient of a short time interval of a solution would leave the extension requirement open.

On p.~177, \G{} compares the symmetry group, as a transformation group, with right or left translations of a “\emph{3-space of constant positive curvature}”, allowing additional half-turns. He then concludes
\begin{quote}
“Hence also the topological connectivity of space must be that of a spherical or elliptical 3-space.”
\end{quote}
The comparison with constant curvature supports a broad reading of \emph{spherical}. Right multiplication by $i$ preserves the round metric on the unit quaternions, so $L(4,1)$ itself has constant positive curvature with the quotient metric. This auxiliary metric need not be the physical spatial metric. On this reading the example is already included. There is also a narrower historical usage. Einstein \cite[\S31]{E} identifies opposite points in the elliptical case, and Luminet \cite[p.~1629]{Lum} documents de Sitter's distinction between $S^3$ and $\RP^3$. Only under this two-space reading is the list incomplete. The lecture gives no explicit definition of the two terms. The following result is independent of that choice.

\begin{theorem}\label{main}
There is a smooth solution of $G_{\mu\nu}=\rho u_\mu u_\nu$ satisfying the above requirements, with compact spacelike Cauchy orbits and space of matter lines
\[
               L(4,1)=S^3/\langle(z_1,z_2)\mapsto(iz_1,iz_2)\rangle .
\]
It is $C^2$-inextendible. The effective connected transitive action on the orbits is that of $\SO$ with stabilizer of order two.
\end{theorem}

\G{} calls the case with a single half-turn fixing a point the \emph{symmetric} case \cite[p.~177]{G}. Adjoining a finite group of rotations normalizing a simply transitive translation group leaves its identity component free. In our example the half-turn lies \emph{inside} the connected group, so the orbit is a proper quotient of that group.

\section{The three possible spacelike orbits}
Use signature $(-+++)$, $8\pi G_{\rm N}=c=1$, $K=-\tfrac12\Lie_n h$ on a spacelike slice with unit normal $n$, and
\begin{equation}\label{constraints}
 E=\tfrac12(R_h+(\tr_h K)^2-|K|_h^2),\qquad
 J=\Div_h K-d\tr_h K .
\end{equation}
For dust with $u=W(n+v)$, $W=(1-|v|_h^2)^{-1/2}$ and zero cosmological constant, $E=\rho W^2$ and $J=-T(n,\cdot)|_{T\Sigma}=E v^\flat$. Nonzero $J$ is precisely tilt in this setting.

The next theorem concerns globally homogeneous \emph{spacelike} data. \G's discussion also allows timelike hypersurfaces of homogeneity \cite[pp.~178--179]{G}, \cite[p.~1403]{Ellis}. The list concerns the data below, so it need not exhaust the full class in the lecture.

\begin{theorem}\label{class}
Let $\Sigma$ be a connected compact smooth three-manifold without boundary, $h$ a Riemannian metric and $K$ a symmetric two-tensor, both smooth. Suppose their common symmetry group is transitive and $J\ne0$ somewhere. Then $\Sigma$ is diffeomorphic to $S^3$, $\RP^3$ or $L(4,1)$. All three occur for rotating dust as in Theorem~\ref{main}.
\end{theorem}
\begin{proof}
The group preserving both tensors is closed in the compact Lie group of isometries of $h$. Its identity component $G$ is transitive. Indeed its orbits have the same dimension as the full orbits, hence are open, and $\Sigma$ is connected. The stabilizer at a point acts faithfully on the tangent space, since an isometry is determined by its value and differential there. It fixes the invariant unit field $w=J^\sharp/|J|$, so it embeds in $\mathrm O(2)$ on $w^\perp$.

Suppose a rotation on this plane has angle different from $0,\pi$ modulo $2\pi$. Its fixed vectors on the plane vanish and the symmetric endomorphisms commuting with it are scalar. By transitivity $K=A h+B w^\flat\otimes w^\flat$ for constants $A,B$. The scalar $\Div w$ is constant, hence zero by integration against Riemannian volume density, with no orientability assumption. Since $h(\nabla_w w,w)=0$, contraction gives $J(w)=B\Div w=0$, contrary to $J(w)=|J|$. Thus the rotation subgroup has at most two elements. Its index is at most two, so the stabilizer is finite and $\dim G=3$.

An abelian $G$ gives a commuting invariant frame with constant coefficients for $h,K$ and hence $J=0$. In the nonabelian case a bi-invariant inner product makes $\langle[X,Y],Z\rangle$ a nonzero alternating three-form. In an orthonormal basis the brackets are therefore the cyclic brackets of $\mathrm{su}(2)$ up to scale. The simply connected covering group is $\SU$ and $\Sigma=\SU/F$ for a finite stabilizer $F$.

In this presentation the differential at the base point of each $f\in F$ is $\Ad_f$, by differentiating $f\exp(tX)f^{-1}$. Thus every stabilizer element preserves orientation and the preceding bound gives $|\Ad F|\le2$. The kernel in $\SU$ is $\{1,-1\}$. A lift of a half-turn is a unit imaginary quaternion and squares to $-1$. Consequently $F$ is trivial, central of order two, or conjugate to $\{1,-1,i,-i\}$. With $q=z_1+jz_2$ the right action of $i$ multiplies both complex coordinates by $i$. Since $\SU$ is simply connected, $F$ is the fundamental group. In particular $L(4,1)$ forces $|F|=4$ and $|\Ad F|=2$. The half-turn is therefore necessary in this case. The construction below works for every subgroup of $\langle i\rangle$.
\end{proof}
\section{An explicit rotating solution}
Identify $\SU$ with the unit quaternions. On the cover let $e_1,e_2,e_3$ be the left invariant fields with values $i/\sqrt{2},j/\sqrt{2},k/2$ at the identity, and write $\sigma^r$ for the dual forms. At time zero take the frame orthonormal and set
\begin{equation}\label{frame}
 [e_2,e_3]=e_1,\qquad [e_3,e_1]=e_2,\qquad [e_1,e_2]=2e_3,\qquad
 K=\begin{pmatrix}-1&0&0\\0&-1&1\\0&1&-1\end{pmatrix}.
\end{equation}
Right multiplication by $i$ changes the frame by $\mathrm{diag}(1,-1,-1)$. It preserves both tensors, including the off-diagonal entry of $K$. Left translations commute with this free deck action. They descend transitively to every quotient in Theorem~\ref{class}.

\subsection*{The constraints}
Put $[e_a,e_b]=c_{ab}^d e_d$ and $\nabla_{e_a}e_b=\Gamma_{ab}^d e_d$, summing repeated indices. At time zero the Koszul and curvature formulas give
\begin{align*}
 2\Gamma_{ab}^d&=c_{ab}^d-c_{bd}^a+c_{da}^b,\\
 (\Ric_h)_{ij}&=\Gamma_{ij}^b\Gamma_{ab}^a-
 \Gamma_{aj}^b\Gamma_{ib}^a-c_{ai}^b\Gamma_{bj}^a,\qquad
 J_i=-\Gamma_{aa}^b K_{bi}-\Gamma_{ai}^b K_{ab}.
\end{align*}
The only nonzero covariant derivatives of the frame are $\nabla_1 e_2=e_3$, $\nabla_2 e_1=-e_3$, $\nabla_1 e_3=-e_2$, $\nabla_2 e_3=e_1$. Thus $\Ric_h=\mathrm{diag}(0,0,2)$, $\tr K=-3$, $|K|^2=5$ and
\begin{equation}\label{values}
 E=3,\qquad J=\sigma^1,\qquad v=e_1/3,\qquad
 W=3/\sqrt8,\qquad \rho=8/3 .
\end{equation}
In particular the momentum constraint permits the half-turn. Removing the mixed term in $K$ would kill $J$.

The local existence and geometric uniqueness theorem for positive Einstein dust \cite[preprint, Theorem~2.1 and Corollary~2.2]{CB} gives a smooth development. Equivalently one may solve the homogeneous evolution equations with constraints propagated by the Bianchi identities. Uniqueness preserves the data symmetries. In Gaussian normal time the homogeneous spatial flux has zero divergence by compactness. The continuity equation gives $n\log(\rho W)=\tr K$. Geodesic motion gives $u(W)=-g(u,\nabla_u n)=W^2 K(v,v)$ and $u(W)=W n(W)$ by homogeneity. Hence initially
\[
                  n\log\rho=\tr K-K(v,v)=-26/9 .
\]
This proves nonconstancy without any assumption on late-time evolution.

\subsection*{Following the matter}
Use proper time $s$ from the initial surface and carry initial labels along the dust geodesics. Then $u=\partial_s$. Unit-speed geodesic motion gives $\Lie_u u^\flat=(\nabla_u u)^\flat+\tfrac12 d\,g(u,u)=0$. Thus the spatial part of $u^\flat$ stays equal to $\beta=b\sigma^1$ with $b=1/\sqrt8$. On the cover, invariance under the half-turn gives
\begin{equation}\label{metric}
 g=-ds^2+2\,ds\,\beta+H_{ij}(s)\sigma^i\sigma^j,\qquad
 H=\begin{pmatrix}a&0&0\\0&y&z\\0&z&w\end{pmatrix}.
\end{equation}
Products of one-forms in the metric are symmetric. Here $H$ is the induced metric on an orbit. The spatial metric defined by orthogonal projection off the dust in \cite[eqs.~(11)--(12)]{G} is $H+\beta\otimes\beta$. In particular, writing $\Delta=yw-z^2$, we have
\begin{equation}\label{mass}
 D=-\det [g]_{(u,e_1,e_2,e_3)}=(a+b^2)\Delta,\qquad
 \rho\sqrt D=m>0 .
\end{equation}
The second identity follows from $\Div_g(\rho u)=0$ in the transported volume frame. Moreover $d\beta(e_2,e_3)=-b$. Hence $(u^\flat\wedge du^\flat)(u,e_2,e_3)=b$ throughout, proving rotation in the sense of \cite[eqs.~(6)--(7)]{G}.

Take the maximal open time interval $I$ containing zero for the homogeneous evolution with $H$ positive definite. To specify the continuation criterion, the lapse and shift are $N=(1+\beta^T H^{-1}\beta)^{1/2}$ and $X=H^{-1}\beta$. The normal is $(u-X)/N$, so $W=N$, $v=X/N$. Writing $S_{ij}=\rho\beta_i\beta_j$ and $E=\rho N^2$, the evolution reads
\begin{align*}
 H'&=\Lie_X H-2NK,\\
 K'&=\Lie_X K+N\left(\Ric_H+(\tr_H K)K-2KH^{-1}K
              -S+\tfrac12(\tr_H S-E)H\right).
\end{align*}
The lapse has no spatial derivatives. Invariant-frame spatial operations are algebraic in the brackets and the data. Together with \eqref{mass} these equations give a smooth ordinary differential equation on $H>0$. At a finite endpoint where $H,H'$ have finite limits with $H>0$, the first equation recovers a finite limiting $K$. The constraints pass to the limit, and local existence and uniqueness continue the solution.

The function $s$ is temporal on $I\times\Sigma$. On every compact time slab the speeds of causal curves parametrized by $s$ are uniformly bounded in a fixed background metric, by $H(\dot x+X,\dot x+X)\le N^2$. An inextendible causal curve therefore traverses every slice, since an interior limiting time would give an endpoint. Each slice is Cauchy. The lines $I\times\{x\}$ have quotient space exactly $\Sigma$, with the quotient topology by openness of projection. This verifies I--III.

For $F=\langle i\rangle$ the kernel of the left action is the intersection of all conjugates of $F$, namely $\{\pm1\}$. The class of $i$ fixes the identity coset and acts there by a half-turn. The connected group preserving the data has dimension three by the proof of Theorem~\ref{class}, so this $\SO$ already fills it.

The identity component of the spacetime isometry group preserves the scalar curvature $R_g=\rho$ and the timelike line determined by the Einstein tensor $G=\rho u^\flat\otimes u^\flat$. Connectedness fixes the sign of $u$. Since $\rho'(0)=W n(\rho)|_{s=0}\ne0$, the initial slice is a connected component of the level set $\{\rho=\rho(0)\}$. Each point of the slice has a connected orbit in that level set, so the slice is preserved. Restriction is faithful, since fixing the slice pointwise and preserving $u$ fixes the full first jet of the isometry there.

Any isometry fixing an initial point preserves the nonzero gradient of $\rho$ there, hence the normal and the local level surface. Its differential preserves the data, $J$ and the simple Ricci eigendirection $\mathbb R e_3$. Its differential on the slice must therefore be $\mathrm{diag}(1,\epsilon_2,\epsilon_3)$ with $\epsilon_j=\pm1$. As $K_{23}=1$, the signs agree. This realizes precisely \G's symmetric case. The matter-line space has fundamental group $C_4$, distinguishing it from both classical spaces.

\section{Why no regular extension exists}
A maximal interval of spacelike orbits could in principle end at a regular null hypersurface. There is a second difficulty. An extension need not respect the symmetry or carry the dust. We first show that any such extension would force regular limiting coefficients in \eqref{metric}.

\begin{proposition}\label{limit}
If this solution embeds isometrically as a proper open subset of a connected Hausdorff $C^2$ Lorentzian four-manifold, some endpoint $s_*$ of $I$ is finite, $H$ has a one-sided $C^2$ limit there, and $\rho_*>0$, $D_*>0$, $\Delta_*>0$.
\end{proposition}
\begin{proof}
There is a timelike geodesic segment $\gamma$ reaching a first exit point in the extension at finite affine parameter. Indeed points of a connected Lorentzian manifold can be joined by a finite chain of timelike geodesic segments, allowing either time direction. The equivalence classes are open by taking a common local timelike future in a convex normal neighborhood. Stop such a chain from the interior to the exterior at its first exit. Along the last segment $s$ is strictly monotone. An interior limiting time would trap its tail in a compact slab whose image is closed in the Hausdorff extension. The exit point would then be interior. Thus $s$ approaches an endpoint of $I$.

Let $Y_i$ be the three fundamental Killing fields for left translation, with generators $e_i(1)$. In a parallel frame along $\gamma$ they solve the Jacobi equation with continuous coefficients up to the exit, so their components and first derivatives have finite limits. At a lift $q$ of a spatial point their change of basis from the $e_i$ is $\Ad_{q^{-1}}$. These matrices have determinant one and range over a compact set with bounded inverses. Thus boundedness of the Gram matrix of the $Y_i$ implies boundedness of $H$ and $D$, even if the spatial label fails to converge.

On the interior the spacetime scalar curvature is $\rho$, by the trace equation. Hence $\rho$ is bounded along $\gamma$. With compatible volume orientation, \eqref{mass} gives
\begin{equation}\label{clock}
 m\,\frac{ds}{d\tau}=\rho\,\vol_g(\dot\gamma,Y_1,Y_2,Y_3).
\end{equation}
The right side stays bounded. Consequently $s_*$ is finite. For a local unit timelike field $T$ near the exit, the Einstein tensor satisfies in the interior
\begin{equation}\label{boost}
                 m^2 g(u,T)^2=G(T,T)\,\rho D .
\end{equation}
All factors on the right are bounded. Since $g(u,u)=-1$, this bounds the components of $u$ in a regular local orthonormal frame and hence in a regular chart.

Initial positions on a final tail of $\gamma$ and their dust velocities now lie in a compact subset of the extension's tangent bundle. Local geodesic existence gives a common positive lifespan in both directions. Choose one point with $|s-s_*|$ smaller than that lifespan. By uniqueness, its extended geodesic agrees with the original dust line until $s_*$, since the latter exists throughout the intervening interval. Thus a \emph{single fixed label} reaches a regular point of the extension.

Along this line the Jacobi argument applies again. Now the change of frame is constant, and the Jacobi equation gives continuous limits also of the second derivatives. The Gram matrix $H$ has a one-sided $C^2$ limit. Scalar curvature has a finite limit on the same line, so $m^2=\rho_*^2D_*$ forces both $\rho_*$ and $D_*$ positive. As $a_*\ge0$, \eqref{mass} gives $\Delta_*>0$.
\end{proof}

\begin{proof}[Completion of the proofs of Theorems \ref{main} and \ref{class}]
Suppress stars at the limiting orbit. The screen matrix $P=\left(\begin{smallmatrix}y&z\\z&w\end{smallmatrix}\right)$ is positive definite by semidefiniteness and $\Delta>0$. If $a>0$, the continuation criterion contradicts maximality. Suppose $a=0$.

Extend the coefficient functions in \eqref{metric} by their quadratic Taylor polynomials on the other side of $s_*$. This gives an auxiliary $C^2$ Lorentzian metric near the limiting slice since $D>0$. Only its one-sided jets are used. No symmetry has been extended in the hypothesized ambient manifold. The slice is null with generator $\ell=e_1$, since $g(\ell,\cdot)=b\,ds$ there. Its null second fundamental form on the screen is
\[
 2B=(\Lie_\ell g)|_{\langle e_2,e_3\rangle}
      =\begin{pmatrix}-4z&y-2w\\ y-2w&2z\end{pmatrix}.
\]
Indeed $[\ell,e_2]=2e_3$ and $[\ell,e_3]=-e_2$. Multiplication gives $\theta=\tr(P^{-1}B)=0$ everywhere on this slice, hence $\ell(\theta)=0$. The null generators are pregeodesic, say $\nabla_\ell\ell=\kappa\ell$. The twist-free null Raychaudhuri equation therefore gives
\begin{equation}\label{null}
 \Ric_g(\ell,\ell)=\kappa\theta-\ell(\theta)-\tr((P^{-1}B)^2)
       =-\frac{(y-2w)^2+8z^2}{2\Delta}\le0 .
\end{equation}
But continuity from the interior gives $\Ric_g(\ell,\ell)=\rho_* b^2>0$ by the Einstein equation. This excludes the last possible endpoint. This argument applies to all three quotients at both ends of~$I$.
\end{proof}
\subsection*{A direct curvature check}
For an independent derivation of \eqref{null}, use index $0$ for $u$ and write $Q^a{}_c=\Gamma^a_{c1}$ for the spacetime connection. On the limiting slice the Koszul formula gives
\[
 Q=\begin{pmatrix} t&0\\r&-t\end{pmatrix}\oplus P^{-1}B,\qquad
 t=\frac{a'}{2b},\qquad r=\frac{a'}{2b^2}.
\]
In particular $\tr Q=0$. Before taking the limit $\Gamma^0_{11}=aa'/(2(a+b^2))$, so its time derivative at the limit is $2t^2$. The spatial derivatives of invariant coefficients vanish. In the Ricci contraction the bracket term cancels the difference between $\Gamma^a_{1c}$ and $\Gamma^a_{c1}$ by torsion freeness. Thus
\[
 \Ric_{11}=\partial_s\Gamma^0_{11}+\Gamma^c_{11}\Gamma^a_{ac}
             -\tr(Q^2)
           =2t^2-t\tr Q-2t^2-\tr((P^{-1}B)^2),
\]
which gives the same sign even when the shear vanishes.

\clearpage
\section{Scope and previous work}
The lens space itself is classical. Koike, Tanimoto and Hosoya \cite[preprint, eqs.~(158), (161)]{KTH} already list $L(4,1)$ and, at $n=1$ in (161), $L(4,3)$. Conjugating one complex coordinate interchanges the two up to orientation. The latter formula even exhibits an order-four action in the second factor. For the broader Riemannian classification see also \cite[\S2]{LSS}. A deck isometry of a single spatial metric need not preserve its second fundamental form. The distinction between spatial and spacetime identifications is central in \cite{TKH}. Conversely, preserving the evolving data alone need not leave a globally transitive group on the quotient. Here the right action preserves $K$ and commutes with every left translation.

Ozsv\'ath and Sch\"ucking \cite{OS62,OS69} studied finite rotating universes. Their 1969 dust model with $S^3$ spatial sections is homogeneous in spacetime. Its rest density is therefore constant, so it falls outside Postulate III. In our example the symmetries act transitively on the matter lines while the density varies along them.

Tilted homogeneous cosmologies have a long history \cite{KE,Ellis}. The one-axis case belongs to the established non-tumbling Bianchi IX dynamics \cite{KKP}. There is also extensive prior work on singularities. In particular Rendall's perfect-fluid results \cite[Theorem~3.1 and Proposition~4.1]{R} cover dust on a contracting branch, and Lin and Wald \cite{LW} study recollapse of type IX. For the distinct vacuum horizon problem see \cite{CR}. Our local boundary argument avoids needing recollapse or estimates through a singular regime.

The point of Theorem~\ref{class} is the restriction imposed by an invariant \emph{pair} with nonzero momentum. It would be false for a general homogeneous metric alone. Theorem~\ref{main} realizes the exceptional orbit under the global requirements on matter lines. We make no priority claim for the quotient, the local dynamics or the occurrence of singularities.

\subsection*{Verification}
The standalone source archive is also embedded in the PDF. The following checks use Lean 4.37.1 without external packages.
\begin{itemize}
\item \texttt{Rotating.obstruction} in \texttt{Stabilizer.lean} checks the planar rotation argument. In \texttt{Deck.lean}, \texttt{Rotating.Q4.classify} checks the subgroup alternatives in an adapted quaternion basis. The same file checks freeness, descent, transitivity on representatives and the nontrivial stabilizer.
\item \texttt{Constraints.lean} evaluates the Koszul contractions, \eqref{values}, the density rate and half-turn invariance over the rationals.
\item \texttt{Endpoint.lean} checks the scalar bounds from \eqref{clock}--\eqref{boost}, the limiting determinant alternatives, the screen algebra and the contradiction given the continuation and optical identities. \texttt{Direct.lean} checks the second curvature contraction given the displayed connection blocks and derivative. The independent SymPy script \texttt{Check.py} computes \eqref{null} directly from the four-dimensional connection before specializing to $a=0$.
\end{itemize}
The Lean checks cover parts of the proofs. The passage from smooth actions to the isotropy hypotheses, covering theory, Einstein evolution, causal and Jacobi arguments and the geometric Raychaudhuri equation are proved or invoked in the text. The archive does not give a formal proof of either theorem in full.

\smallskip\noindent{\footnotesize\textbf{Use of AI tools.} This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.\par}

\end{document}